\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,needspace}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor}
\usepackage[hidelinks]{hyperref}
\definecolor{navy}{HTML}{184B57}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,pdfauthor={m1tsake}}
\allowdisplaybreaks[2]
\newcommand{\N}{\mathbb N}
\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\Aut}{Aut}
\newcommand{\src}[1]{\texttt{\detokenize{#1}}}
\newcommand{\ind}{\mathbf1}
\newcommand{\repo}{https://github.com/mitsake-math/colored-irregular-hosts}
\newcommand{\arch}{https://github.com/FlareZ123/sniper/blob/87b9d341a12d525f4a5bb4e15e91bbc863cfa4f0/problems/colored-f-irregularity/im-results}
\newcommand{\oldarch}{https://github.com/FlareZ123/sniper/blob/3bb03544b5d0965078571d0905126405d7e5bcc7/problems/colored-f-irregularity}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{\bfseries Prescribed orders for irregular hosts\\of totally colored graphs}
\author{m1tsake\thanks{Contact: \href{https://orcid.org/0009-0009-7377-4289}{ORCID 0009-0009-7377-4289}.}}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
Fix a finite connected simple graph $F$ on at least three vertices, with arbitrary colors on its vertices and edges. For every nonnegative integer $D$, every sufficiently large integer $N$ is the order of a connected host in which the numbers of actual color-preserving copies of $F$ through the individual vertices are pairwise distinct and strictly exceed $D$. The host has exactly the vertex-color and edge-color ranges of $F$. For nonstars we adapt the grouped construction of Agent54: the final order remainder is placed in one bulk class, without destroying the signed comparison that separates vertices in that class. For stars we give an exact-order construction with pairs of complementary neighborhoods, accounting also for copies centered on the opposite side. The statement for all connected templates, with these copy and palette conventions, has been formalized in Lean.
\end{abstract}
\section{The incidence problem}
A finite simple graph cannot give all its vertices different ordinary degrees when it has at least two vertices: the two extreme degrees $0$ and $n-1$ cannot coexist. A different outcome is possible if edges are replaced by copies of a larger fixed graph. Given a colored pattern $F$ and a colored host $H$, write $\dd_F(v;H)$ for the number of copies of $F$ containing $v$. This is an incidence number, not the count with a prescribed vertex of $F$ mapped to $v$.

Dovzhenok and Filuta \cite{DF} proved the uncolored existence assertion for connected patterns of order at least three. Schreib \cite[Theorem 1.1]{Schreib} gives a connected uncolored construction. Prescribed orders are already known in special cases: for the uncolored path $P_4$, Dovzhenok \cite{Path} constructed an irregular host of every order $N\ge6$. Dovzhenok \cite[\S4, Problem~1(1)]{Dov} asked the corresponding question for arbitrary total colorings, after establishing the colored clique case. A public December 2026 research archive \cite{Archive,A54,A77} gives the weak existence result: infinitely many pairwise nonisomorphic hosts. The nonstar construction in \cite[\S1]{A54} also makes the least incidence grow along a sequence of orders. A sequence of orders, however, may miss infinitely many integers. Nor can one fill its gaps by appending isolated vertices: the host would disconnect, and the new incidence numbers would be zero.

\Needspace{9\baselineskip}
\begin{theorem}[Prescribed order]\label{thm:main}
Let $F$ be a finite connected simple undirected graph on $k\ge3$ vertices, with arbitrary maps on its vertices and edges into color sets. For each $D\in\N$ there is $N_0=N_0(F,D)$ such that, for every integer $N\ge N_0$, there is a connected simple graph $H$ on exactly $N$ vertices with the following properties:
\begin{enumerate}
\item The sets of vertex colors in $F$ and $H$ agree, and so do the sets of edge colors.
\item The map $v\mapsto\dd_F(v;H)$ is injective and $\dd_F(v;H)>D$ for every $v$.
\end{enumerate}
\end{theorem}
Here $\N=\{0,1,2,\ldots\}$ and $F$ includes its coloring; a total coloring is not required to be proper. A copy is specified by a vertex set and an edge set on it; extra edges of $H$ may be omitted. On an uncolored four-cycle, for instance, the four ways to delete one edge give four different $P_4$ copies on exactly the same vertices. This distinction matters even for one color. No oriented, induced, or rooted variant is asserted.

\paragraph{Scope and attribution.}
The contribution is the passage to \emph{every} sufficiently large order while keeping the lower bound, connectivity, and original colors. The nonstar roles, tags, groups, and signed collision mechanism are from the public A54 reconstruction \cite[\S\S2--7]{A54}; that account credits A81, A76, and A84 for its antecedents. We explain where its estimates survive a nondivisible order. Our star construction uses a separate device and does not claim the older all-stars existence theorem \cite{A77}. We make no priority claim for the weak problem or for prescribed order in individual special cases. Sections~\ref{sec:roles}--\ref{sec:sign} give the argument for nonstars; Section~\ref{sec:stars} treats stars. The companion proof \cite{Code} supplies the full finite inequalities referred to below.
\section{Roles and copy counts}\label{sec:roles}
A \emph{placement} is an injective color-preserving homomorphism of $F$ into $H$. Its image consists of its vertex image and the images of the \emph{edges of $F$}. Two placements with the same image differ by exactly one color-preserving automorphism of $F$. Consequently, with $a_F=|\Aut_{\rm col}(F)|$, the number of placements through $v$ is $a_F\dd_F(v;H)$. A placement hitting $v$ has a unique preimage of $v$; we may sum over all source roots, but must keep the same factor $a_F$ at each host vertex. The factor is never computed numerically.

We describe the nonstar argument first. A \emph{role graph} $R$ is a finite colored graph with vertex set $I$. Its purpose is to separate large classes of host vertices before assigning individual codes. Projecting a copy onto $R$ gives a colored homomorphism $\phi:F\to R$, not necessarily an injection. For a root $x$ and such a map with $\phi(x)=i$, put
\[
 P_{x,\phi}(w)=\prod_{y\ne x}w_{\phi(y)},\qquad
 U_i(w)=\sum_{x,\phi:\,\phi(x)=i}P_{x,\phi}(w).
\]
Let $s_i$ be the least degree of a source vertex of the color of $i$; $V_i(w)$ denotes the same sum restricted to $\deg_F x=s_i$. Repeated roles in the product remain repeated factors.
\begin{lemma}[Private roles and weights, after A54]\label{lem:weights}
One may choose a finite connected $R$ with no extra colors and positive integer weights $w_i$ so that (i) every source vertex $x$ of the color of $i$ has a placement into $R$ rooted at $i$; (ii) the $U_i(w)$ are positive and pairwise distinct, and so are the $V_i(w)$.
\end{lemma}
\begin{proof}
We recall the finite certificate behind \cite[\S2]{A54}. Form two kinds of blocks, each a copy of $F$. In the block--role incidence graph each role supports one block of each kind with any prescribed matching source position. The incidence graph can be chosen with no cycle of length at most eight: use coordinates in a finite group with one distinguished generator per (kind, position) and no nonempty reduced relation of length at most eight. To obtain such a group, for each bounded reduced word use its successive prefix states to specify partial permutations for the letters, complete these to permutations, then take the product of the resulting finite permutation groups. The word moves its initial state in its own factor. More explicitly, block $(b,g)$ contains role $(\text{color}(x),h_{b,x}g)$ at position $x$. An incidence cycle without backtracking would read a short reduced relation. Insert just the template edges inside each block and take a connected component. Two blocks cannot share two roles, so edge colors are consistent. Each whole block meeting the component stays in it.

For two distinct roles $i,j$, at most one block through $i$ is bad in the following sense: it contains $j$, or an off-root member shares a block with $j$. Indeed two such routes through different first blocks would produce a cycle of length $4,6$, or $8$. Of the two witnesses for any matching source position at $i$, therefore, one has all off-root images nonadjacent to $j$. Its monomial in $U_i$ cannot occur in $U_j$: every source root has a neighbor, whose image at a root $j$ would have to be adjacent to $j$. Choosing a minimum-degree witness yields the same distinction for $V_i,V_j$. All coefficients are nonnegative, and each polynomial has a nonzero term. The finitely many inequalities survive simultaneous evaluation at positive integers: encode bounded exponent vectors by distinct base-$B$ powers, then use a second base larger than the coefficient sums. This is the private-block calculation in \src{RoleWeightsWitness} and \src{RoleWeightsTemplate}.
\end{proof}
Choose $Q>10$ so large that the intervals $[(1-1/Q)^{k-1}V_i,(1+1/Q)^{k-1}V_i]$ are disjoint with positive gaps. All constants below may depend on this finite role data and $F$, but not on $N$.

\section{Putting every order on the scale}\label{sec:orders}
Set $W=\sum_iw_i$. Choose six positive integer exponents $a_1<\cdots<a_6$ and a denominator $A$ divisible by ten. We require
\begin{equation}\label{eq:exponents}
 2a_j<a_{j+1},\qquad 2a_6<A,\qquad \sum_{j=1}^6 a_j>9A/10 .
\end{equation}
We also avoid $u a_j=v a_\ell$ for $j\ne\ell$, $1\le u,v\le k$, and $a_j(r_i-d_i)=A$ for the finitely many collision ranks defined in Section~\ref{sec:sign}. These exclusions involve only the role data. To see there is room, divide $(30,61,123,248,498,998)$ by $2000$ and perturb all six coordinates by the same sufficiently small positive rational. The strict inequalities persist; each forbidden equation either has at most one bad perturbation or is already impossible. Clear denominators, multiplying further by ten if needed.

Given $N$ large, take the unique $t=3^e$ with
\[
 Wt^A\le N<W(3t)^A,\qquad X=t^A,\quad G=t^{A/10},
 \quad \ell_j=t^{a_j},\quad L=t^{\lfloor(A-1)/2\rfloor}.
\]
Thus $N\asymp X$, all widths $\ell_j$ are odd divisors of $L$, and $t$ tends to infinity through the brackets as $N$ increases. The $G$ groups carry ordinary vertices; there are $T=|I|\sum_j\ell_j$ additional tag vertices. Write
\[
 N-T=WL K+\rho,\quad 0\le\rho<WL;\qquad
 h=\left\lfloor K/(2G^2)\right\rfloor,\quad
 K-h\binom G2=Gc+u,\ \ 0\le u<G .
\]
For $0\le b<G$ put $M_b=L(c+bh+\ind_{b\ge G-u})$ and $S=\sum_bM_b=LK$. Use capacities
\begin{equation}\label{eq:capacity}
 n_{ib}=w_i M_b+\rho\,\ind_{(i,b)=(i_0,0)}
\end{equation}
for a single fixed role $i_0$. The sum of these capacities and $T$ is exactly $N$. Uniformly in $b$, $M_b\asymp X/G$, $S\asymp X$, and $M_{b+1}-M_b\ge Lh\gg X/G^2$. Indeed $K\asymp X/L$, the triangular budget uses at most $K/4$, and $K/G^2\to\infty$ by $2(A/10)+\lfloor(A-1)/2\rfloor<A$. Notably $\rho=O(L)=o(X/G^2)$. The exceptional vertices belong to an ordinary class from the start: none are appended to a finished graph.
\paragraph{Digit margins.}
Fix a stage of width $\ell=2\nu+1$. With a fixed integer $v\ge32Q$, let $H_\ell=\lfloor X/(v\ell^2)\rfloor$. For the $\nu$ steps to the midpoint distribute $H_\ell$ consecutive units per step cyclically over the $G$ groups, continuing the cycle from one step to the next; mirror on the other half. In each group integrate these increments from zero at the midpoint, with opposite signs on the two halves. The resulting offset row has sum zero, is nondecreasing, and has magnitude at most $\lceil\nu H_\ell/G\rceil$. Add it to the constant row $M_b/\ell$ and multiply by $w_i$. In the exceptional class add $\lfloor\rho/\ell\rfloor$ to \emph{every} entry, then one more to its final $\rho\bmod\ell$ entries. Write $m_{ibj}(z)$ for the resulting integer margin. Its sum is $n_{ib}$. Uniformly it has size $\asymp X/(G\ell)$; by making $v$ large the relative error around uniform can be kept within the coefficient bands chosen after Lemma~\ref{lem:weights} (the extra rounding costs less than one per entry relative to $\rho/\ell$).

For a span $\Delta=z'-z>0$, each row difference is nonnegative. The aggregate over all groups at role $i$ is between $\Delta w_iH_\ell$ and $\Delta(w_iH_\ell+1)$. In particular the final $+1$ is \emph{not} paid once per group. On removing up to $k$ groups the lower bound remains at least $\Delta w_i(H_\ell-k\lceil H_\ell/G\rceil)$: the exceptional correction is nonnegative and need not be used for the lower bound. This is $\gg\Delta X/\ell^2$, even if $H_\ell<G$, because both $H_\ell$ and $G$ diverge.
\begin{lemma}[Exact words]\label{lem:words}
In each class $(i,b)$ one can assign to its $n_{ib}$ vertices distinct six-digit words with exactly the specified one-coordinate margins.
\end{lemma}
\begin{proof}
Here is the finite criterion verified in \src{A54LabelMargins}, an alternative to the flow argument of \cite[\S3]{A54}. For $q$ coordinates, $n$ slots, margins at most $Cn/\ell_j$, widths $\ell_j\ge4C$, and $\prod\ell_j\ge n(8C)^q$, successively refine the prefix classes. Put $K_j=\lfloor\ell_j/(4C)\rfloor\ge\ell_j/(8C)$. Split each prefix fiber into chunks of at most $K_j$ slots. The prescribed digits can be assigned without repetition within any chunk: choose an assignment maximizing the number of distinct (chunk,digit) pairs. If a pair repeats, swap one occurrence with a slot outside the two bad sets (its digit already occurs in the first chunk, or its chunk already has the first digit). Each bad set has size at most $K_j Cn/\ell_j$, so the switch is possible. It gains two pairs and loses at most one. Thus each refined fiber has at most the number of chunks in its old fiber. Starting from $n\le\prod K_j$ gives singleton fibers at the end. In our case $C=3$ suffices eventually; $n_{ib}=O(X/G)$ and $\prod\ell_j/(X/G)\to\infty$ by \eqref{eq:exponents}. No joint digit uniformity is assumed.
\end{proof}
\section{Bulk vertices and tag vertices}
Make the ordinary class $(i,b)$ from the words of Lemma~\ref{lem:words}; also make one tag $(i,j,z)$ per role, stage, and digit. All vertices inherit their role color. An edge is possible only when its projected roles are adjacent in $R$, and then inherits that edge color. Subject to that role condition, two ordinary vertices are joined precisely when their groups differ. A tag $(i,j,z)$ is joined to an ordinary vertex precisely when the latter has digit $z$ at coordinate $j$. There are no tag--tag edges. This graph is connected: a fixed role has all its ordinary vertices in a single component, since any two can reach a common vertex of a neighboring role in a third group. Edges lift between neighboring roles, and every tag has an ordinary neighbor by positive margins. Throughout this and the next section we compare \emph{labeled} placements and finally divide by the fixed number $a_F$ of color-preserving automorphisms.

\paragraph{Different bulk classes.}
Fix the source root $x$ and its compatible role map $\psi$. At baseline capacities, ignoring physical coincidences for a moment, the count with the root in group $b$ minus that in group $c>b$ is
\[
 \left(\prod_{y\ne x}w_{\psi(y)}\right)(M_c-M_b)S^{k-2}
       \bigl(\deg_F(x)+O_k(1/G)\bigr).
\]
Indeed, apply inclusion--exclusion to the forbidden events that the ends of a source edge have the same group. Terms in which the root is isolated in the chosen edge set cancel; each single root edge gives the displayed first-order term. In a higher-rank term, summing over an off-root component of size $u$ costs at most $S(\max M_b)^{u-1}$, and differencing a root-component power factors out $M_c-M_b$. At least one additional factor $\max M_b/S=O(1/G)$ remains. Restoring physical injectivity costs $O(X^{k-2})$ choices rooted at any fixed point; allowing the extra slots of \eqref{eq:capacity} costs $O(\rho X^{k-2})$. For a placement using tags, fix their positions and stages as well as the role map. Each tag has an ordinary neighbor; once the ordinary images are chosen, this neighbor determines its digit. At most $k-2$ ordinary images besides the root need be chosen. Thus all such placements cost $O(X^{k-2})$ in total. These errors are smaller than the least adjacent-group gap since $\rho+1=o(X/G^2)$. Across \emph{roles}, the all-bulk leading term is $U_i S^{k-1}+o(X^{k-1})$; its coefficients already separate. In particular every ordinary incidence is of order $X^{k-1}$.

\paragraph{Tag bands and increments.}
Fix tag $(i,j,z)$ of width $\ell=\ell_j$. If precisely the root is a tag, each neighbor of $x$ must use its prescribed digit, and other slots are unrestricted. Dropping distinctness and group conditions gives the product of the corresponding digit totals or full role capacities. Requiring even all ordinary groups to be distinct costs only a relative $O(1/G)$, by a union bound over pairs: no group carries more than $O(1/G)$ of any constrained or free total. On scaling by $\ell^{s_i}/S^{k-1}$ the minimum-degree roots give the positive $V_i$ band chosen after Lemma~\ref{lem:weights}, with an arbitrarily small fixed relative slack chosen at the margin stage; higher degrees have an additional $1/\ell$. A placement with another tag has $O(X^{k-2}/\ell^{s_i})$ possibilities: the root's neighbors are all ordinary, and the extra tag outside these neighbors is determined by its stage, role, and one recorded ordinary neighbor. The contribution therefore stays within disjoint bands for distinct roles of equal scale; unequal scales separate by their powers $a_js_i$. Tag counts all diverge, but are $o(X^{k-1})$.

It remains to separate digits in the same band. For a jump $\Delta=z'-z>0$ choose in every class one permutation taking the low-digit slots into the high-digit slots. Use that permutation on \emph{every} ordinary position of the class, including the unrestricted ones. This injects the one-tag placements into the higher side even though the two actual fibers need not be nested. To count unused placements, mark one constrained position of a minimum-degree sector. Choose there a fresh slot outside the aligned low fiber; use old constrained slots elsewhere, unrestricted slots at other positions, always using new groups. The fresh mass is $\gg\Delta X/\ell^2$ even after deleting $k$ groups; the other constrained choices have mass $\gg X/\ell$ each. This gives a gain $\gg\Delta X^{k-1}/\ell^{s_i+1}$, which dominates the multitag error as $\ell=o(X)$. Hence all tags are separated.

\section{Why the first unequal digit has a sign}\label{sec:sign}
Let $v,v'$ be two ordinary vertices of the same role $i$ and group. Their words differ by Lemma~\ref{lem:words}. Let $j$ be the \emph{first} differing coordinate; orient the pair so that its digit increases there by $\Delta>0$. Through-both copies cancel. For an exclusive placement, retain its source root $x$, role map, set of tagged positions with their stages, and every off-root ordinary image (none is $v$ or $v'$). Keep only injective off-root ordinary images satisfying all ordinary-edge and role constraints, with no adjacent tagged positions. Since the two roots have the same role and group, the resulting skeletons are common to both. For each tagged position, all its ordinary neighbors must give the same digit in its stage. If so, its candidate image is forced; the candidates must also be distinct. These two tests are necessary and sufficient for completion. Thus a change in incidence is a signed count of changes in availability or collisions, not just a count of successful digit tests.

For root role $i$ let $r_i$ be the least $\deg_F(y)-1$ for an incident nonleaf neighbor $y$ of an admissible root, taken over compatible role maps. This class is nonempty for every role in the nonstar case: every source vertex has a nonleaf neighbor (otherwise connectedness makes the graph a star), and private blocks realize the source roles. Define $d_i$, when possible, as the least degree of a stable position $z$ not equal or adjacent to the root, in a compatible configuration with a leaf neighbor $y$ of the root and $\psi(y)=\psi(z)$. Both ranks are positive. The following distinction is the source of the minus sign in A54, \cite[\S7]{A54}.
\begin{enumerate}
\item With exactly one tag, an adjacent nonleaf tag changes availability when its other neighbors all agree with the changed root digit. Call its signed increment $E_j$. A lone leaf tag is available on both sides.
\item With one changing root-leaf tag and one stable tag, the changing leaf is always available. The stable tag's availability cancels. The sole discrepancy is failure of injectivity when their forced candidates coincide. The candidates can coincide only at the same role and stage and with the same digit. The valid count equals the available count minus the available collisions; subtracting the two sides therefore gives the term $-C_j$. Two root leaves at once collide on both sides or neither. Put $C_j=0$ if the stable tuple does not exist.
\end{enumerate}
For any differing stage $b$ define $E_b,C_b$ likewise with the sign of the digit comparison there. The exact signed difference of labeled counts equals $\sum_b(E_b-C_b)+R_1+R_2$. The first residual has a varying nonleaf neighbor and at least two tags. In the second there are at least three tags, no varying nonleaf neighbor, and a varying leaf must collide with a stable tag on an invalid side. Otherwise admissibility is identical for both skeletons. This classification is an identity before any asymptotic estimates are used.

At the first differing stage the increases obey, with the second line omitted for an empty tuple,
\begin{equation}\label{eq:sign}
 E_j\asymp \Delta\,X^{k-2}/\ell_j^{r_i+1},\qquad
 C_j\asymp \Delta\,X^{k-3}/\ell_j^{d_i+1}.
\end{equation}
To see the bounds, erase both roots before permuting the ordinary slots. In the root class each compared digit loses \emph{one} slot, so every fresh-slot difference, including that of the exceptional class, is unchanged. Align the two fibers by one permutation per class. For $E$ there are $k-2$ free ordinary positions, at least $r_i$ subject to the same digit test; for $C$ there are $k-3$, at least $d_i$ subject to that test. A gain requires one of the tested positions in the fresh set. Summing over which one gives the upper bound; taking a minimum-rank sector, first marking one fresh position and using distinct groups for the others gives the lower bound. Each ordinary choice supplies order $X$, each tested choice loses a factor $\ell_j$, and the marked fresh choice loses one \emph{additional} $\ell_j$ and gains $\Delta$. The fresh-mass bound after removing groups is essential here: a single group need not contain a single extra slot.

At a later stage $b>j$ the two absolute bounds are $O(X^{k-2}/\ell_b^{r_i})$ and $O(X^{k-3}/\ell_b^{d_i})$: discard the fresh requirement but retain all digit constraints. The residual bounds are $O(X^{k-3}/\ell_j^{r_i})$ and $O(X^{k-4}/\ell_j^{d_i})$, respectively. Indeed, for $R_1$ fix a varying nonleaf neighbor, its stage is not earlier than $j$ and its other neighbors are constrained; one additional forced tag removes a free ordinary choice. For $R_2$ fix the colliding leaf and stable tag on the invalid side, so the latter's neighbors must have the changed digit, with at least a third tag forced. For a fixed role/stage header, every other tag is determined by its ordinary neighbors. There are only boundedly many headers. If there is no stable tuple the second residual vanishes.

In powers of $t$, the principal exponents in \eqref{eq:sign} (apart from $\Delta$) are $A(k-2)-a_j(r_i+1)$ and $A(k-3)-a_j(d_i+1)$. They are unequal by construction. Each residual is smaller than its own family's principal term since $\ell_j=o(X)$. Every later term is smaller than its own first term since $a_{j+1}>2a_j$ and both ranks are positive. Earlier stages agree. Thus the larger first term fixes a strict sign, positive in the $E$ branch and negative in the $C$ branch. This proves separation within every ordinary class; it does not assume that increasing the digit always increases the incidence. The uniform lower bounds already obtained give $>D$ after division by $a_F$, simultaneously for all sufficiently large $N$.
\section{Stars: complementary half-neighborhoods}\label{sec:stars}
Let the template be $K_{1,m}$, $m\ge2$, with center color $\gamma$. A leaf type $t$ is the ordered pair (leaf color, incident edge color); its multiplicity is $m_t$. Fix a cyclic word with $m_t$ occurrences of each $t$ per period of length $m$. Denote its $j$th symbol by $\tau(j)$ and the number of $t$'s in the first $j$ symbols by $a_t(j)$. We now count \emph{actual} subgraphs directly. Put
\[
\begin{gathered}K=128m^2,\qquad s=2\lfloor N/(2K)\rfloor,\qquad h=s/2,\\
\epsilon=N\bmod2,\qquad p=(N-2s+\epsilon)/2=mM+u,\qquad 0\le u<m.\end{gathered}
\]
One side of a bipartite host consists of $s$ centers of color $\gamma$, numbered $1,\ldots,s$. On the other side put $s-\epsilon$ calibration leaves and $p$ free pairs of leaves; there are exactly $N$ vertices in all. Give each leaf its type's color and each edge incident with it its type's edge color. Of the pairs, $m_t M+a_t(u)$ have type $t$. Their two neighborhoods are complementary $h$-subsets of the centers, to be chosen later. Calibration leaf $j$, for $1+\epsilon\le j\le s$, has type $\tau(u+j-\epsilon)$ and neighborhood $\{j,\ldots,s\}$. The number of type-$t$ neighbors of center $i$ is therefore
\[
 B_{it}=m_t M+a_t(u+i-\epsilon),\qquad
 C_i=\prod_t\binom{B_{it}}{m_t},\qquad w_{it}=C_i\,m_t/B_{it}.
\]
Here $C_i$ counts stars centered at $i$, and $w_{it}$ counts those also using a \emph{specified} type-$t$ neighbor. A star pointing the other way is possible only if every vertex color equals $\gamma$ and all edge colors agree: all neighbors on the designated center side have color $\gamma$, and a leaf-side center has only one incident edge color. Set $\lambda=1$ in precisely that case and $0$ otherwise. The incidence at a type-$t$ leaf with neighborhood $A$ and at center $i$ is respectively
\begin{align}
 \dd(A,t)&=\sum_{i\in A}w_{it}+\lambda\binom{|A|}{m},\label{eq:leaf}\\
 \dd(i)&=C_i+\lambda\left[p\binom{h-1}{m-1}
           +\sum_{j=1+\epsilon}^i\binom{s-j}{m-1}\right].\label{eq:centre}
\end{align}
Each pair has exactly one leaf incident with $i$, and both have degree $h$; this explains why \eqref{eq:centre} is independent of the later choices. A star with at least two leaves has a unique center, so no copy is counted twice by the two orientations.

\paragraph{Separating the fixed incidences.}
All the $C_i$ increase strictly: from one row to the next exactly one positive binomial factor grows. The correction in \eqref{eq:centre} is nondecreasing. Write $C_-=\min C_i$ and $C_+=\max C_i$. Since $M/s\to(K-2)/(2m)>60m$, the binomial product bound $C_+/C_-\le(1+s/(M-m+1))^m<2$ holds for sufficiently large $N$. In particular the sum in \eqref{eq:leaf} is at most $s C_+/M<C_-/4$. If $\lambda=1$, also $C_-\ge\binom p m$ and $\binom{s}{m}/\binom{p}{m}\le(s/(p-m+1))^m<1/4$. Thus every leaf has incidence strictly below every center.

For fixed $i$, all $B_{it}/m_t$ lie in the same interval $[M+\lfloor(u+i-\epsilon)/m\rfloor,M+\lfloor(u+i-\epsilon)/m\rfloor+1]$. Changing the type in any row changes $w_{it}$ by at most $C_+/M^2$. Between nested distinct suffixes an extra row supplies at least $C_-/(M+s+m)$, whereas all common rows combined can lose at most $s C_+/M^2$, strictly less. The correction $\lambda\binom{|A|}{m}$ is monotone in the right direction. This separates all calibration leaves, even those of different types.

\paragraph{Choosing the pairs.}
For fixed $t$ the weights
\[
 w_{it}=\binom{B_{it}-1}{m_t-1}\prod_{z\ne t}\binom{B_{iz}}{m_z}
\]
are nondecreasing in $i$. A step can be flat only if $m_t=1$ and the new calibration leaf has type $t$. Two successive steps cannot both be flat because that symbol then occurs only once per period $m\ge2$. There are consequently at least $h$ distinct weights. Fix representatives for $h$ strictly increasing weights. From them choose $a=\lfloor h/2\rfloor$, and fix $h-a$ further indices outside the representatives. Moving the increasing $a$-tuple of representatives from the leftmost to the rightmost one index at a time gives at least $a(h-a)+1$ different sums $z$ of $h$ weights: each move increases the sum. For the two complementary neighborhoods the incidences are $z+c$ and $T_t-z+c$, where $T_t=\sum_iw_{it}$ and $c=\lambda\binom{h}{m}$. Any set of forbidden values $E$ excludes at most $2|E|+1$ sums, including equality of the complementary pair. Starting with the calibration values and adding each chosen pair gives $|E|=O_m(s)$ throughout, whereas the number of candidate sums grows quadratically in $s$. Hence every pair can be chosen with two new incidences.

The minimum weight is $\gg_m M^{m-1}$ by the binomial formula, and every leaf has a neighbor; thus the minimum incidence diverges. For $\epsilon=0$ the first calibration leaf joins all centers. For $\epsilon=1$ calibration leaf $2$ joins all but center $1$, which belongs to a free half containing another center once $h\ge2$. All leaves meet the connected component of the centers. This proves the star branch.

\begin{proof}[Completion of Theorem~\ref{thm:main}]
Both branches use only colors taken from $F$ and give positive incidence at every vertex for sufficiently large $N$. Any one actual copy contains every vertex and edge color used by $F$, giving the reverse inclusions of palettes. Taking the threshold for the branch in question large enough for its minimum incidence to exceed $D$ completes the proof.
\end{proof}
\section{Verification and scope}
The mathematical object checked in the accompanying Lean development is the actual, unlabelled copy incidence on \emph{all} vertices. Its final theorem, \src{B4.prescribedOrder_}\allowbreak\src{connected_}\allowbreak\src{originalPalette} in \src{B4/}\allowbreak\src{PrescribedConnected.lean}, returns a host on \src{Fin N}; its inequalities are strict, and its two palette statements are equalities of ranges. The labels of \src{Fin N} specify order, not any condition on the copy colors. For stars the file \src{B4/PrescribedStars.lean} gives the sufficient threshold $2K\max\{64(K+1),D+1\}$, $K=128m^2$. Neither this bound nor a least threshold for nonstars is claimed optimal.

The source and cold-build record are deposited at the immutable revision in \cite{Code}. The project pins Lean 4.19.0 and mathlib revision \texttt{c44e0c8}. The record covers 141 content modules, 756 named public theorems, and a transitive axiom audit of 3,293 safe kernel declarations. The two final declarations use only \src{propext}, \src{Classical.choice}, and \src{Quot.sound}. The source audit rejects proof placeholders, additional axioms, and \src{native_decide}. Finite regressions exercise the case where the gradient height is smaller than the group count; these checks are not a replacement for the quantified theorem. To reproduce the recorded run, enter a clean copy of the revision's \src{lean} directory with the pinned toolchain and run \src{bash verify.sh}. The archive includes dependency pins, checksums and the original verification log.

\paragraph{Methodology and limitations.}
AI was deeply involved in exploring constructions, finding prior work, developing the proof, formalization, and manuscript preparation. GPT-6.2 Astra was used in the research and drafting; GPT-6.2 Sol was used in the Lean development. The human contributor understands parts of the argument, not every detail. A separate GPT-6.2 Astra instance reviewed the draft; this was not external human peer review or certification. In particular the kernel verifies a specified formal statement, not the editorial presentation, correct attribution, or priority. Independent readers may usefully check the copy convention against Dovzhenok's, the signed two-tag collision in Section~\ref{sec:sign}, and the passage from the archive's sequence to every order. The theorem gives no conclusion here for disconnected, directed, or induced patterns.

{\small\begin{thebibliography}{9}\setlength{\itemsep}{2pt}
\bibitem{DF} T. Dovzhenok and A. Filuta,
\emph{A Complete Proof of the Strong Conjecture about $F$-Irregular Graphs},
\href{https://arxiv.org/abs/2609.19245v1}{arXiv:2609.19245v1} (2026).
\bibitem{Schreib} J. A. Schreib, \emph{A construction of $F$-irregular graphs},
\href{https://arxiv.org/abs/2609.07745v1}{arXiv:2609.07745v1} (2026).
\bibitem{Path} T. S. Dovzhenok, \emph{Proof of the $F$-irregular graph conjecture for the path $P_n$}, \emph{Problems of Physics, Mathematics and Technics}, no.~1(66) (2026), 53--58. \href{https://doi.org/10.54341/20778708_2026_1_66_53}{doi:10.54341/20778708\_2026\_1\_66\_53}.
\bibitem{Dov} T. Dovzhenok, \emph{Totally colored $(F,\varphi)$-irregular graphs},
\href{https://arxiv.org/abs/2612.05704v1}{arXiv:2612.05704v1} (2026), \S4, Problem 1(1).
\bibitem{Archive} \emph{Colored $F$-irregularity}, public research archive,
\href{\oldarch/README.md}{FlareZ123/sniper, revision \texttt{3bb03544}} (2026).
\bibitem{A54} Agent54, \emph{Grouped bulk and sparse codes: independent analytic reconstruction for all connected nonstars}, 6 December 2026, \S\S2--7,
\href{\arch/grouped-bulk-reconstruction-agent54.md}{archival note, revision \texttt{87b9d341}}.
\bibitem{A77} Agent77, \emph{Every totally colored star has infinitely many irregular hosts}, 5 December 2026,
\href{\oldarch/im-results/all-colored-stars-agent77.md}{archival note, revision \texttt{3bb03544}}.
\bibitem{Code} m1tsake, \emph{Prescribed-order totally colored irregular hosts},
\href{\repo/tree/fd1c11067ef24391e7cbbf1f5ce1f79cabf6c521/lean}{Lean source and verification record, revision \texttt{fd1c1106}} (2027).
\end{thebibliography}}
\end{document}